\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Finite Tests at Each Large Prime Period Decide Whether an Exponentially Scaled Chain's Critical Values All Vanish},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Lap}{\Delta_t}
\allowdisplaybreaks[1]

\title[Finite tests at large prime periods]{Finite Tests at Each Large Prime Period Decide Whether an Exponentially Scaled Chain's Critical Values All Vanish}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25770105}{December 29, 2026, 22:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PKNVN.XLCXX}{mathpreprints.org/PKNVN.XLCXX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We study real analytic nearest-neighbor actions on a cycle of $q$ sites with step $t=2\pi p/q$ and positive edge weights, in which the perturbation at each site enters through the product of a common amplitude $s$ and $e^{\lambda u}$, where $u$ is the displacement of that site and $\lambda\ne0$ is real. With one vertex fixed, the action has a critical value near the undisplaced configuration, and this value is an analytic function of $s$ and of the starting phase. We show that finitely many Taylor coefficients at each large prime period determine whether these critical values vanish at all periods. Let $I\subset(0,\pi)$ be an open interval. Suppose that for every step in $I$ whose reduced denominator is a sufficiently large prime $q$, and for every starting phase, the critical value vanishes through order $N(q)$ in $s$, where $N(q)\to\infty$ arbitrarily slowly. Then the critical values vanish identically at every rational step in $I$, on a common range of amplitudes over each compact subinterval. This follows from a joint analytic normal form. Locally in the step, after an analytic change of the vertex coordinate and subtraction of consecutive differences, each edge is the negative square of the displacement increment times a positive analytic function. No fixed finite order of vanishing suffices, and for $\lambda=0$ the normal form can fail. In the proof we approach each rational step through long tested cycles and obtain a periodic variational equation in the limit. A comparison of its actions for both signs of the amplitude eliminates the resonant terms.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/PKNVN.XLCXX}{mathpreprints.org/PKNVN.XLCXX} and \href{https://github.com/david44hello/paper_prime_period_normal_form/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 22:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25770105}{doi:10.5281/zenodo.25770105} (latest \href{https://doi.org/10.5281/zenodo.25770104}{25770104}) \textperiodcentered{} \href{https://github.com/david44hello/paper_prime_period_normal_form/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_prime_period_normal_form/tree/main/lean}}
\setcounter{footnote}{2}
\section{Introduction}
Consider a cyclic chain of \(q\) vertices with step \(t=2\pi p/q\) and
reference phases \(y,y+t,\ldots,y+(q-1)t\).
At zero amplitude all common displacements are critical and the only
null direction of the Hessian is this translation. The local critical
value with one vertex fixed is therefore well defined for each cycle
under a small perturbation. The allowed size of the perturbation can
depend on the cycle. We ask when tests on selected periods imply
an analytic change of coordinates, uniform in the step, restoring
the common-displacement family. We show that it is enough to test
prime periods, and at each of them only finitely many Taylor
coefficients of one scalar critical value for each starting phase.

Let \(I\subset(0,\pi)\) be a nonempty open interval,
\(\TT=\RR/(2\pi\ZZ)\) and \(\lambda\in\RR\setminus\{0\}\).
Take a real analytic function \(L(y,d,z;t)\) near
\(\TT\times\{0\}\times\{0\}\times I\), satisfying
\begin{equation}\label{eq:base}
 L(y,d,0;t)=-\tfrac12 k(y,t)d^2+O(d^3),\qquad k(y,t)>0.
\end{equation}
The variable \(d\) is the excess of the phase increment over \(t\), and
\(z\) is the amplitude at the first vertex of the edge.
At a rational step \(t=2\pi p/q\) in lowest terms, put \(y_j=y+jt\)
and \(u_q=u_0\). The action is
\begin{equation}\label{eq:action}
 \mathcal S(y,t,s;u)=\sum_{j=0}^{q-1}
  L(y_j+u_j,u_{j+1}-u_j,s e^{\lambda u_j};t).
\end{equation}
The scaling models, for instance, a perturbation whose size at
a lifted phase \(x\) is proportional to \(e^{\lambda x}\), with the
parameter at vertex \(j\) taken to be \(s e^{-\lambda y_j}\).
The product at \(x=y_j+u_j\) is single valued in the reference phase.

Set \(u_0=0\) and solve \(\partial_{u_j}\mathcal S=0\) for
\(1\le j<q\), taking the germ with \(u=0\) at \(s=0\).
The restricted Hessian at zero has quadratic form
\(-\sum_j k(y_j,t)(v_{j+1}-v_j)^2\) with \(v_0=v_q=0\).
It is negative definite, so the solution and its value
\(E(y,t,s)\) are analytic in \(y,s\) for each such \(t\).
We call \(E\) the anchored critical value.

\begin{theorem}\label{thm:action}
Let \(\lambda\ne0\), \(I\) and \(L\) be as above, with \eqref{eq:base}, and let
\(E\) be the anchored critical value.
Suppose that for every sufficiently large prime \(q\) and every reduced
step \(t=2\pi p/q\) in \(I\), the Taylor coefficients of \(E(y,t,s)\)
in \(s\) through degree \(N(q)\) vanish identically in \(y\), where
\(N(q)\to\infty\) along the primes.  Then every point of \(I\)
has a neighborhood such that for \(t\) in this neighborhood there are functions
\(a(y,z;t)\) and \(W(y,z;t)\) near \(z=0\), both zero at \(z=0\), and
\(K(y,d,z;t)>0\) near \(d=z=0\), all jointly real analytic and
\(2\pi\)-periodic in \(y\), with
\begin{equation}\label{eq:normal}
\begin{split}
 &L\big(y+a(y,z),\,d+a(y+t+d,z e^{\lambda d})-a(y,z),
                       \,z e^{\lambda a(y,z)};t\big)\\
 &\hspace{12mm}=W(y+t+d,z e^{\lambda d})-W(y,z)
                                    -\tfrac12 d^2 K(y,d,z;t).
\end{split}
\end{equation}
Here and below we sometimes omit \(t\) from function arguments.
In particular, for every compact subinterval of \(I\) there is
\(s_0>0\) such that for all rational steps in this subinterval and all
phases \(y\) the critical configuration with \(u_0=0\) continues analytically
to \(|s|<s_0\), and its value \(E(y,t,s)\) is zero there.
\end{theorem}

More generally, it suffices that for every rational \(t_0\in I\) there is
a sequence of tested reduced steps \(t>t_0\) with \(q\to\infty\),
\(q(t-t_0)\) bounded, and the tested orders tending to infinity.
The prime hypothesis supplies these by rounding \(qt_0/(2\pi)\)
strictly upwards for large primes \(q\). In particular one can use
an arbitrarily sparse infinite subsequence of prime denominators,
testing all the indicated numerators for those primes.

To see the consequence of \eqref{eq:normal}, change variables by
\[
            u_j=b_j+a(y_j+b_j,s e^{\lambda b_j};t).
\]
For the edge starting at \(j\) take the first arguments in
\eqref{eq:normal} to be \(y_j+b_j\) and \(z=s e^{\lambda b_j}\),
and take \(d=b_{j+1}-b_j\). The second endpoint therefore has
arguments \(y_{j+1}+b_{j+1}\) and \(z e^{\lambda d}=s e^{\lambda b_{j+1}}\).
Each substitution is locally invertible since its derivative in
\(b_j\) at \(s=0\) is one. The \(W\) terms telescope. The action becomes
a sum of negative squares of \(b_{j+1}-b_j\) with positive weights.
Every constant list \(b_j=b\) is critical with value zero, and its
Hessian is strictly negative transverse to these lists.
The equation \(b+a(y+b,s e^{\lambda b};t)=0\) fixes the anchor.
Compactness in phase and step gives the common amplitude range,
independently of \(q\). This also proves necessity of the tests.

\paragraph{The role of the hypotheses.}
The edge \(-d^2/2+z\cos(3y)\) passes the first-order tests at all
prime denominators greater than three by summing the Fourier mode.
At \(t=2\pi/3\), if that step belongs to \(I\), the first coefficient
is \(3\cos(3y)\). It is essential that higher-order tests can detect
an obstruction at a lower period.
For any fixed integer \(m\ge1\) the edge \(-d^2/2+z^{m+1}\)
passes all tests through order \(m\). Its anchored value has leading
term \(q s^{m+1}\), since the displacements start at order \(m+1\).
Thus a fixed finite order cannot suffice.
The nonzero exponent matters as well. For \(\lambda=0\) the edge
\(-d^2/2+zd\) passes every test because the linear increments sum
to zero. But in \eqref{eq:normal} the coefficient of \(zd\) on the
left would have phase mean one, as the change contributes a
difference of translates. On the right the mean would be zero.

\paragraph{Related questions.}
Periodic invariant curves of a fixed rational rotation in analytic
families of exact twist maps are studied by Fierobe and Sorrentino
\cite{FS}. In \eqref{eq:action} the step also enters the edge
itself and the amplitudes depend on the displacements. The issue is
propagation from other periods to a specified rational step.
Our use of Fourier division in a complex step variable was motivated
by the two divisions for billiards in \cite[\S4]{Phase}, including
the estimate of \cite[Lemma 3.5]{Collar}, and their
modification for filled twist bands in \cite{Chen}. We give our
division argument here. No existence or rigidity theorem for billiards
is needed.

\subsection*{Idea of the proof}
We remove the unwanted constant and linear terms in the edge increment
\(d\) at successive orders in \(z\),
by changes of the vertex coordinate and by subtracting consecutive
differences. Each removal requires a periodic solution \(v\) of an equation
\(v(y+t)-v(y)=f(y)\), where \(f\) is a coefficient of such a term.
At a rational step \(t_0=2\pi p_0/q_0\) the Fourier coefficients of \(f\)
with index divisible by \(q_0\) are an obstruction. The hypothesis need not
say anything about the period \(q_0\) itself, and the first example above
shows that low-order tests at other periods need not see these coefficients.

To test them we approach \(t_0\) by tested steps \(t=t_0+\nu\) on long
cycles, with \(q\nu\) bounded, and scale the amplitude \(s\) as a suitable
power of \(\nu\). Passing to momentum variables, we show that the stationary
chains converge, order by order in the scaled amplitude, to stationary
loops of a variational equation in one continuous variable
(Section~\ref{sec:formal}). Its kinetic weight is the harmonic mean of
\(k\) over the \(q_0\) translates, and its drift and its potential are,
after completing the square, exactly the resonant parts that we want to
remove. Since the tested orders
tend to infinity, the limiting loops have zero action to all orders.

If only a potential is present, a computation to second order shows that it
vanishes. The main step is the case of a drift and a potential together
(Section~\ref{sec:real}). Even when the effective amplitude is an even
power of the original one, the unique formal solution in that power gives
loops for both signs by analytic shooting. We continue these loops to
arbitrarily large height. If the resonant terms did not vanish, the action
at large height would be governed by a nonnegative function \(H\) with
zeros, the same for both signs, and by a term of lower order with a
coefficient \(D_\pm\) that depends on the sign. At each zero of \(H\) both
\(D_+\) and \(D_-\) are nonnegative and their sum is positive. Where
\(D_\pm>0\), the cost of passing a zero of \(H\) grows with the size of the
loop, at a rate determined by the order of the zero. For each sign,
boundedness of the action therefore forces a zero of a certain order at which
\(D_\pm\) vanishes, and it excludes certain other orders at zeros where
\(D_\pm>0\). A zero with \(D_\pm=0\) for one sign has \(D_\mp>0\) for the
other, and this makes the two sets of restrictions incompatible
(Section~\ref{sec:crossing}).

All resonant coefficients therefore vanish at every rational step, the
difference equations have solutions that are analytic in \(t\), and
\eqref{eq:normal} follows as a formal series. For convergence
(Section~\ref{sec:converge}) we let \(t\) be complex. Away from the real
axis each inverse difference operator is bounded by a constant times
\(1/|\operatorname{Im}t|\). The recursion uses two of them, and a contraction
argument for \(|s|\le c|\operatorname{Im}t|^4\) bounds the \(j\)th Taylor
coefficient of the stationary solution in \(s\) by
\(C_1(C_2|\operatorname{Im}t|^{-4})^j\). A logarithmic mean over small disks
removes the singular factor on the real axis.

\section{Rigidity of the limiting variational equation}\label{sec:real}

Let \(T>0\). In this section unmarked integrals are over a period
of length \(T\), and \(\av f=T^{-1}\int f\). A stationary loop solves the
Euler--Lagrange equation with both value and derivative periodic.

\begin{proposition}\label{prop:real}
Let \(A,C,B\) be real analytic \(T\)-periodic functions with
\(A>0\), \(\av{C}=\av{B}=0\), and let \(\mu\ne0\) be real.
Write \(X=x+u(x)\) and \(w=r e^{\mu u(x)}\). Consider
\begin{equation}\label{eq:real-action}
 \int\left\{-\tfrac12 A(X)\big(u'-wC(X)\big)^2
                       +\tfrac12 w^2B(X)\right\}\dd x .
\end{equation}
Suppose for a dense set of initial points \(y\) there is a formal
stationary \(T\)-periodic loop \(u=O(r)\), that is, a power series in \(r\) whose
coefficients are \(T\)-periodic functions of \(x\), with \(u(y)=0\) and
action identically zero as a series in \(r\).
Then \(C=B=0\).
\end{proposition}

\begin{proof}
We first obtain a foliation by stationary loops for each sign of
the amplitude. Its large loops will impose conflicting conditions
on the cost of traversing one turn.

\subsection{Shooting and a change of coordinate}

We can take \(\mu>0\) by replacing \(u(x)\) by \(-u(-x)\)
and reflecting the arguments of \(A,C,B\) if necessary.
Use the momentum \(P=A(X)(u'-w C(X))\) of the negative of
\eqref{eq:real-action}. The first order system is analytic near
\(u=P=r=0\). At this solution the linearization for fixed \(r=0\)
is \(\dot P=0,\ \dot u=P/A(x)\), where dots denote differentiation
in \(x\) of the linearized variables. Starting at \(u(y)=0\),
the derivative of \(u(y+T)\) with respect to initial momentum is
\(\int 1/A>0\). Thus a unique small analytic initial momentum
makes \(u(y+T)=0\), uniformly for \(y\) modulo \(T\).
Its Taylor series must be the formal initial momentum wherever
the latter was given. The momentum mismatch and the action
therefore vanish to all orders for a dense set of \(y\).
Analyticity gives periodicity and zero action for every \(y\)
and all small real \(r\) of either sign.

Fix \(r=\sigma\in\{1,-1\}\). For every sufficiently negative \(a\)
we obtain a stationary loop with \(u(0)=a\) by taking
\(a+u_0(x+a)\), where \(u_0\) is the loop just constructed
at \(y=a,\ r=\sigma e^{\mu a}\). Translation of the integral
shows that the action is still zero. The derivative in \(a\)
tends uniformly to one at the negative end by the analytic
dependence and periodicity in the starting point.

We now straighten the kinetic energy. Set \(Z=e^{\mu u}\) and
take the unique periodic solution of \(F'+\mu F=AC\).
The identity
\[
       (ZF(X))'=ZF'(X)+ZA(X)C(X)u'
\]
removes the term linear in the velocity. Put
\[
 a_0=\av{\sqrt A},\qquad f(0)=0,\quad f'=\sqrt A/a_0,\qquad
 Y=f(X)=x+v,\quad p=Y',\quad M=e^{\mu v}.
\]
Then \(f(X+T)=f(X)+T\) and \(Z=M b(Y)\), where
\(b(Y)=\exp(\mu(f^{-1}(Y)-Y))\). Define, with \(X=f^{-1}(Y)\),
\[
 V(Y)=\frac{A(X)}{2a_0^2},\quad
 J_0(Y)=\frac{b(Y)F'(X)}{a_0^2},\quad
 H(Y)=\frac{b(Y)^2(AC^2-B)(X)}{a_0^2}.
\]
Negate \eqref{eq:real-action} and divide by \(a_0^2\).
Since \(\int A(X)X'\,\dd x=\int_0^T A(X)\,\dd X\), our loops
are stationary with
\begin{equation}\label{eq:straight}
 \int\left(\tfrac12 p^2+V(Y)+\sigma M J_0(Y)
                      +\tfrac12 M^2 H(Y)\right)\dd x
           =c_*:=a_0^{-2}\int_0^T A(X)\,\dd X .
\end{equation}
The potential \(U(x,Y)\) comprising the last three terms uses
\(M=e^{\mu(Y-x)}\). The equation is \(Y''=U_Y(x,Y)\).
If \(H\equiv0\), then \(\av{AC^2}=\av{B}=0\), proving the
proposition. Suppose henceforth that \(H\not\equiv0\).

\subsection{Ordered continuation}

Use the initial value \(\alpha=Y(0)=f(a)\) as parameter.
The derivative \(Y_\alpha\) is positive on the initial family
since \(f'>0\). Continue the analytic branch in increasing
\(\alpha\) while \(Y_\alpha>0\), keeping \(v\) periodic.
We claim that \(\max v\) becomes arbitrarily large.

Otherwise \(\alpha\) has a finite upper endpoint. Along a final
part of the branch \(v\) is bounded below by order, and bounded
above by assumption. The equation bounds \(v''\), so periodicity
bounds \(v'\) as well. Compactness and monotonicity give a limiting
solution in \(C^1\), hence in \(C^2\) by the equation.
The positive periodic Jacobi fields \(Y_\alpha\), normalized by
their maxima, have a subsequence converging in \(C^1\) by the
same argument using their uniformly bounded equation coefficients.
The limit \(J_*\) has maximum one and solves
\(J_*''=U_{YY}(x,Y)J_*\) on the limiting solution. A zero of this
nonnegative field would have zero derivative, contradicting uniqueness.

The Jacobi field with data \((0,1)\) is
\[
           J_*(0)J_*(x)\int_0^x J_*(s)^{-2}\,\dd s .
\]
Its value at \(T\) is positive. Shooting for
\(Y(T)=\alpha+T\) thus continues the branch analytically
through the endpoint. Periodicity of the derivative and
\eqref{eq:straight} persist by analytic identity. The new
initial-value derivative at the endpoint equals \(J_*/J_*(0)\)
by uniqueness for the two endpoint values. It stays positive
on an extended interval, a contradiction.

\subsection{Bounds at large height}

Write \(R=\max M\). Vary \(Y(x)\) to \(Y(x+\epsilon)\).
After translating the integral, the only change is multiplication
of \(M\) by \(e^{\mu\epsilon}\). Stationarity gives
\(\int M^2 H=-\int \sigma M J_0\). Together with
\eqref{eq:straight} this gives \(\int p^2=O(1+R)\).
The periodic quantity \(E=p^2/2-U(x,Y)\) satisfies
\begin{align}
 E'+2\mu E&=\mu(p^2-2V-\sigma M J_0),\label{eq:upperE}\\
 E'+\mu E&=\mu(p^2/2-V+M^2H/2).\label{eq:lowerE}
\end{align}
For \(c>0\) the periodic inverse of \(\partial_x+c\) integrates
against \(e^{-cs}/(1-e^{-cT})\) at delay \(0\le s<T\).
This kernel has positive upper and lower bounds. By
\eqref{eq:upperE}, \(\|E\|_\infty=O(1+R)\), so for large \(R\)
\[
    p^2/M^2-H(Y)=O(1/R)
       \qquad\text{wherever}\qquad v\ge\max v-2T .
\]
Start at a maximum of \(v\) and follow it for one period or until
its first drop by \(2T\), whichever comes first. On this portion
\(Y\) covers all residues modulo \(T\). Its net change is \(T\)
without a drop, and at most \(-T\) in case of a drop.
Since \(R\) can be arbitrarily large, \(H\ge0\). At the maximum
\(p=1\), so \(H\) has a zero by compactness.

Put \(h=\sqrt H\) with the nonnegative square root. On a period
\[
 \int (p^2+M^2 H)/2\,\dd x
 \ \ge\ \int |p|M h(Y)\,\dd x
 \ \ge\ R e^{-2\mu T}\int_0^T h(Y)\,\dd Y .
\]
The final inequality uses the portion just described and a
primitive of \(h\) on the line. By \eqref{eq:lowerE} and boundedness
of \(V\), \(E\ge cR-O(1)\) everywhere for a fixed \(c>0\).
At a minimum of \(v\) we have \(p=1\) and
\(E\le 1/2+\|V\|_\infty+M\|J_0\|_\infty\). Thus
\(\min M\ge c'R\) for large \(R\) with some \(c'>0\).
In particular \(\alpha\) tends to \(+\infty\). At the other end
\(v\) tends uniformly to \(-\infty\) by the small family and
boundedness of \(f(X)-X\). Thus for each sign the ordered
family fills the whole cylinder of periodic \(v\).

\subsection{A bound on comparison loops}

Write \(P_*(x,Y)\) for the slope of the unique extremal in
this family through \((x,Y)\). It is analytic since
\(Y_\alpha>0\), and invariant under \((x,Y)\mapsto(x+T,Y+T)\).
The equation gives
\((P_*)_x+P_*(P_*)_Y=U_Y\), so
\[
                  P_*\,\dd Y+(U-P_*^2/2)\,\dd x
\]
is closed on the cylinder with this identification. Its period
is \(c_*\) by integration along one extremal. Every piecewise
smooth periodic \(v\) gives a loop with that same period. Its action
in \eqref{eq:straight} exceeds or equals \(c_*\) since the
difference is \(\int(p-P_*)^2/2\).

Take the periodic solution \(J\) of \(J'+\mu J=h\) and put
\(D_\sigma=\sigma J_0+\mu J\). Integration of
\((MJ(Y))'=M h(Y)p-\mu M J(Y)\) gives, with \(D=D_\sigma\),
\begin{equation}\label{eq:loop-bound}
 \mathcal L_D[v]:=\int\left(\tfrac12(p-M h(Y))^2+M D(Y)\right)\dd x
       \ \ge\ c_*-\int V(Y)\,\dd x .
\end{equation}
Equality holds throughout the stationary family. Thus for a
constant \(C_0\) the left side is bounded below by \(-C_0\) on
all comparisons, and bounded above by \(C_0\) along solutions
with \(\min M\to\infty\). Also \(D_++D_-=2\mu J>0\) by the
positive kernel. The zeros of \(H\) are finite in number modulo \(T\)
and of even order. Both \(h\) and the two \(D\) functions are analytic
up to each zero from each side.

\subsection{The largest order of vanishing}

Let \(2N\) be the largest order of a zero of \(H\). For \(R>1\) put
\[
 W(R)=
 \begin{cases}
 \log R,&N=1,\\
 R^{(N-1)/(2N)},&N>1 .
 \end{cases}
\]
First, for either \(D\) and every angle \(a\), we claim that for large \(R\)
\begin{equation}\label{eq:offset-bound}
          R D(a)\ge -K\big(R^2 H(a)+W(R)\big)
\end{equation}
with \(K\) independent of \(a\). Choose \(Y(0)=a\bmod T\) so that
\(R\le M(0)\le e^{\mu T}R\). Move \(Y\) forward by \(T\) at speed
\(p=M h(Y)+\sqrt R\), then hold it fixed to time \(T\).
This makes \(v\) periodic. Throughout the construction \(M\asymp R\),
meaning that the ratio stays between two positive constants.
The rise takes at most
\[
             K_1\int_0^T\frac{\dd Y}{R h(Y)+\sqrt R}
                          \le K_2 W(R)/R=o(1).
\]
Indeed the speed is at least \(\sqrt R\), and near a zero of order
\(2d\) the root \(h\) is comparable to distance to the power \(d\).
Splitting there at distance \(R^{-1/(2d)}\) gives the bound.
The absolute cost of the rise is \(O(W(R))\). When \(D(a)<0\)
the remaining cost is at most \(K_3 R^2 H(a)+c_1 R D(a)\)
for a fixed \(c_1>0\). The lower bound in \eqref{eq:loop-bound}
proves \eqref{eq:offset-bound}. In particular each \(D\) is
nonnegative at every zero of \(H\).

Choose a sign with \(D>0\) at a zero of order \(2N\).
On its high solutions put \(R=\max M\), so \(M\asymp R\), and
write \(D^+=\max(D,0)\), \(D^-=\max(-D,0)\). Then
\begin{equation}\label{eq:cost-Q}
 c_2 W(R)\ \le\
 Q:=\int\big(\tfrac12(p-Mh)^2+M D^+\big)\dd x
 \ \le\ C_0+\int M D^-\,\dd x .
\end{equation}
For the lower bound restrict to a fixed interval around that
zero with \(D\ge c_3>0\). The integrand dominates a constant
times \(|p|/(h+R^{-1/2})\), by writing
\(|p|\le |p-Mh|+Mh\) and absorbing \(\sqrt R\,|p-Mh|\)
into the square and \(M D^+\). Since \(Y\) winds once, the integral
dominates a constant times the integral of
\((h+R^{-1/2})^{-1}\) over the interval, which has order \(W(R)\).

If \(N=1\), then \(D^-\le K h\). But
\(\int M h\le T+\sqrt{2TQ}\) since \(\int p=T\), contradicting
\eqref{eq:cost-Q}. Let \(N>1\), \(\beta=(N-1)/(2N)\).
On any negative side of \(D\) next to a zero of \(H\) of order \(2d\),
write \(D=-l s^j+O(s^{j+1})\) at one-sided distance \(s\), where
\(l>0\) and \(j\ge1\) is an integer. Here \(j\ge1\) because \(D\) is continuous
and nonnegative at the zeros of \(H\), so it vanishes at this zero.
Using \(R=s^{-2d/(2-\beta)}\) in \eqref{eq:offset-bound} yields
\begin{equation}\label{eq:order-match}
                 j\ge\frac{2d(1-\beta)}{2-\beta}
                    =\frac{2d(N+1)}{3N+1}.
\end{equation}

There must be equality somewhere. Otherwise on each such side
with \(j<d\) discard distances \(s<R^{-1/(2d-j)}\). There
\(M D^-=O(R^{2(d-j)/(2d-j)})=o(R^\beta)\) by strict
\eqref{eq:order-match}. Outside the discarded parts set
\(g=D^-/h\) and put \(g=0\) on them and at all zeros.
Then \(\|g\|_\infty=o(R^{\beta/2})\), since the ratio is bounded
for \(j\ge d\) and otherwise is \(O(R^{(d-j)/(2d-j)})\).
Thus
\[
 \int M D^-\,\dd x
 \le o(R^\beta)+\int p\,g(Y)\,\dd x+\sqrt{2TQ}\,\|g\|_\infty
 \le \tfrac12 Q+o(R^\beta).
\]
Here an absolutely continuous primitive of \(g\) gives
\(\int p\,g(Y)\,\dd x=\int_0^T g(Y)\,\dd Y\) even with backtracking. This contradicts \eqref{eq:cost-Q}.
At equality \(3N+1\) divides \(2d(N+1)\). Its greatest common
divisor with \(2(N+1)\) divides four and must exceed two since
\(d\le N\). Hence \(N\equiv1\bmod4\) and \(N\ge5\).

We have obtained all the hypotheses of Lemma~\ref{lem:crossing}
below for the two functions \(D_\sigma\). That lemma gives
a contradiction, completing the proof.
\end{proof}
\section{The cost of a second crossing}\label{sec:crossing}

We give the comparison argument in a form allowing bounded errors in
the action. The key point is to compute the leading cost twice, once
on a comparison loop and once in a lower bound for all loops. The
coefficients agree. A smaller positive contribution can then rule
out cancellation even when the leading powers match.

\begin{lemma}\label{lem:crossing}
Let $\mu,T>0$ and let $H$ be a nonnegative, nonzero real analytic
$T$-periodic function with zeros. Write $h=\sqrt H$ and let $2N$
be the largest order of a zero of $H$. Assume $N\ge5$.
Let $D_+,D_-$ be real continuous $T$-periodic functions, analytic
off the zeros of $H$ and analytic up to each zero from either side.
At every such zero suppose $D_\pm\ge0$ and $D_++D_->0$.

For a $T$-periodic Lipschitz function $v$ and $\sigma\in\{+,-\}$ put
\[
 Y=x+v,\qquad p=Y',\qquad M=e^{\mu v},\qquad
 L_\sigma=\tfrac12\big(p-Mh(Y)\big)^2+M D_\sigma(Y).
\]
It is impossible that the following two conditions hold both for $\sigma=+$ and for $\sigma=-$.
\begin{enumerate}
\item The integrals $\int_0^T L_\sigma\,dx$ are bounded below
uniformly over all such $v$.
\item There is a sequence of such $v$ with
$\min M\to\infty$ on which these integrals are bounded above.
\end{enumerate}
\end{lemma}

It suffices in the first condition to test piecewise smooth loops,
by approximation in the uniform and $W^{1,2}$ norms.
We suppress $\sigma$ when the sign is fixed. At a zero $a_i$ write
\[
  h(a_i+s)=A_i|s|^{d_i}(1+O(|s|)),\qquad A_i>0 .
\]
Call the zero \emph{strict} for a sign if $D(a_i)>0$ and
\emph{saturated} if $D(a_i)=0$.

\subsection{The two restrictions for one sign}

Assume both conditions of Lemma~\ref{lem:crossing}. Consider a sign
having at least one strict zero. Let $n$ be the largest $d_i$ among
its strict zeros and suppose $n\ge (3N+1)/4$. In particular $n\ge4$.
We prove the following two assertions.
\begin{enumerate}
\item There is a saturated zero with $d_i=(3n+1)/4$.
\item There is no strict zero with $n/2<d_i<n$.
\end{enumerate}
To see how these suffice, choose a sign for which some zero of order
$2N$ is strict. Then $n=N$. The saturated zero given by the first
assertion is strict for the opposite sign. Thus the largest strict
index $n'$ for the opposite sign satisfies $n'\ge(3N+1)/4$.
Applying the first assertion again produces a zero strict for
the original sign with index
\[
             N/2 < (3n'+1)/4 \le (3N+1)/4 < N .
\]
This contradicts the second assertion. It remains to prove the two
assertions for the fixed sign.

\subsection{Cost near a strict zero}

Put $b_d=(d-1)/(2d)$ and $b=b_n$. Fix small disjoint intervals about
the strict zeros, with $D$ bounded below by a positive constant and
with no other zeros of $H$ in their closures. On the interval about
$a_i$ put
\[
     g_i(Y,M)=\sqrt{M^2 h(Y)^2+2M D(Y)}-M h(Y).
\]
The inequality $L\ge p g_i$ is an equality when $p=Mh+g_i$.
For $d=d_i>1$ define
\[
 c_i=\int_\RR
 \left(\sqrt{A_i^2 t^{2d}+2D(a_i)}-A_i|t|^d\right)\,dt>0 .
\]
Set $Y=a_i+s$ and $M=R_0 e^{\mu s}$. On integrating over the
interval in $s$ we obtain, as $R_0\to\infty$,
\begin{equation}\label{eq:peakcost}
\begin{aligned}
 \int g_i\,ds
    &=c_i R_0^{b_d}
        +O\big(R_0^{b_d-1/(2d)}\log(2R_0)\big),\\
 \int M\partial_M g_i\,ds
    &=b_d c_i R_0^{b_d}
        +O\big(R_0^{b_d-1/(2d)}\log(2R_0)\big).
\end{aligned}
\end{equation}
The same formulas hold with a fixed smooth cutoff supported in the
interval and equal to one near its center. When $d=1$ both integrals
are $O(\log(2R_0))$.

Indeed, writing $q_i=Mh+g_i$, one has
\[
      g_i=\frac{2M D}{q_i+Mh},\qquad
      M\partial_M g_i=\frac{g_i^2}{2q_i}.
\]
In each expression replace $M,D,h$ by $R_0,D(a_i),A_i|s|^d$.
The relative errors are $O(|s|)$ since the terms forming the
denominators are nonnegative and have those relative errors.
Thus the absolute error is bounded by a constant times
$|s|\sqrt{R_0}/(1+\sqrt{R_0}|s|^d)$. Its integral for $d>1$
has the bound in \eqref{eq:peakcost}. The frozen integral of $g_i$
on the whole line scales as $c_i R_0^{b_d}$ by the change
$t=R_0^{1/(2d)}s$. Differentiating in $R_0$ gives the second
coefficient. Both differentiation on compact parameter intervals
and the $O(1)$ bound on the discarded tails follow from the bound
$C|s|^{-d}$ away from zero. For $d=1$ integrate the bound
$C\sqrt{R_0}/(1+\sqrt{R_0}|s|)$ on the given interval.

Away from the strict zeros define
\begin{equation}\label{eq:pastcost}
 P(Y)=\frac{\mu b}{1-e^{-\mu bT}}
       \sum_{\substack{i\ \mathrm{strict}\\d_i=n}}
          c_i e^{-\mu b\ell_i(Y)},\qquad
 \ell_i(Y)=(Y-a_i)\bmod T\ \in(0,T).
\end{equation}
The function $P$ is positive and smooth near every saturated zero.

\subsection{The comparison loop}

At a saturated zero $a$ consider a side where $D$ is negative.
With $\epsilon\in\{-1,1\}$ specifying that side, as $s\downarrow0$
write
\[
 D(a+\epsilon s)=-c s^j(1+O(s)),\qquad
 h(a+\epsilon s)=A s^d(1+O(s)),\qquad c,A>0 .
\]
Here $j\ge1$ is an integer. For $j<d$ set
\[
 \gamma=\frac1{2d-j},\qquad
 \alpha=\frac{2(d-j)}{2d-j},\qquad
 G=\max_{t\ge0}\left(c t^j-\tfrac12 A^2t^{2d}\right)>0 .
\]
We claim
\begin{equation}\label{eq:gain}
          \alpha\le b,\qquad
          \alpha=b\ \Longrightarrow\ G\le P(a).
\end{equation}

Let $a$ tend to $+\infty$ through translates by integer multiples of
$T$. Set $R=e^{\mu(a+T)}$, $R_x=R e^{-\mu x}$ and fix a maximizing
$t$ in the definition of $G$. The slow part of the loop follows
\[
                    Y_s(x)=a+T+\epsilon t R_x^{-\gamma}.
\]
Start at $Y(0)=Y_s(T)-T$ and rise at the speed $p=q(Y)$ specified
below until meeting $Y_s(x)$ at time $\tau$. Then follow $Y_s$
to time $T$, giving periodic $v$. On the rise put $Z=e^{\mu Y}$ and use
\[
 q(Y)=
 \begin{cases}
 \sqrt{Z^2h(Y)^2+2Z D(Y)} & \text{in the strict intervals},\\
 Z h(Y)+\sqrt{Z|D(Y)|}+R^b & \text{elsewhere}.
 \end{cases}
\]
Up to height $a+T+1$ we have $Z\asymp R$ and $q\ge c_0R^b$
for large $R$, with $c_0>0$. Integrating $1/q$ gives the rising arc,
which therefore meets the slow part in time $\tau=O(R^{-b})$.

First replace $M$ by $Z$ in the rising cost. In each strict interval
$L/q=g_i(Y,Z)$. These intervals are crossed once each in full.
By \eqref{eq:peakcost} their total contribution is
\[
       R^b \sum_{\substack{i\ \mathrm{strict}\\d_i=n}}
            c_i e^{-\mu b\ell_i(a)}+o(R^b).
\]
Off these intervals the sum of the kinetic square and the absolute
potential contributes at most a constant times
\[
     \int\frac{R |D|+R^{2b}}{R h+\sqrt{R|D|}+R^b}\,dY=o(R^b).
\]
For the term $R^{2b}$ divide by $R^b$ and use dominated convergence
off the finitely many zeros on a fixed translated interval.
For the first term, at distance $s$ from any remaining zero with
index $d_i$ the integrand is bounded by
$C\min(s^{1-d_i},\sqrt{R s})$ since $|D|\le Cs$.
For $d_i>2$ the integral is $O(R^{(d_i-2)/(2d_i-1)})$
by splitting at $s=R^{-1/(2d_i-1)}$. The exponent is below $b$
since $2d_i-1<3n$. For $d_i\le2$ the bound is $O(\log(2R))$.

Restoring $M=Z e^{-\mu x}$ costs $o(R^b)$. Indeed the integrated
absolute potential at $Z$ is $O(R^b)$ and the relative change
is $O(R^{-b})$. Also
\[
   \int_0^\tau (Z-M)^2 h^2\,dx
       \le C R^{-2b}\int_{\rm rise} Zh\,dY
       = O(R^{1-2b})=o(R^b),
\]
since $q\ge Zh$ and $b>1/3$. Cauchy--Schwarz handles the cross
term with $q-Zh$, whose squared integral in time is $O(R^b)$.

On the slow part $p=O(R^{-\gamma})$ and
$M=R_x(1+O(R^{-\gamma}))$. We have $Mh=O(R^{\alpha/2})$ and
$L=-G R_x^\alpha+o(R^\alpha)$ uniformly. Thus the slow part costs
\[
         -G R^\alpha\frac{1-e^{-\mu\alpha T}}{\mu\alpha}
           +o(R^\alpha).
\]
The uniform lower bound on the total proves \eqref{eq:gain}
by \eqref{eq:pastcost}.

It follows that every negative side satisfies
\begin{equation}\label{eq:ordermatch}
              j\ge\frac{2d(1-b)}{2-b}=\frac{2d(n+1)}{3n+1}.
\end{equation}
This includes $j\ge d$ automatically. Equality implies that
$3n+1$ divides $2d(n+1)$. The greatest common divisor of $3n+1$
and $2(n+1)$ divides four. Since
$d\le N\le(4n-1)/3<(3n+1)/2$, that divisor must be four.
Thus equality requires
\[
       n\equiv1\pmod4,\qquad d=(3n+1)/4,\qquad j=(n+1)/2,
       \qquad \gamma=1/n .
\]

\subsection{A lower bound retaining smaller crossings}

Use smooth cutoffs $0\le\chi_i\le1$ as in \eqref{eq:peakcost}.
For a large fixed constant $B_0$ choose a smooth nondecreasing
function $f$ on $[0,\infty)$ equal to the identity through $B_0$,
with derivative at most one, and constant past $2B_0$. Put
\[
 t=M^{1-b/2}h(Y),\qquad g_0=-M^{b/2} f(t),\qquad
 g=\sum_{i\ \mathrm{strict}}\chi_i g_i+
       \left(1-\sum_{i\ \mathrm{strict}}\chi_i\right)g_0 .
\]
Completing a square gives
\begin{equation}\label{eq:lowercost}
     L\ge p g+V,\qquad V=MD-Mh g-\tfrac12g^2 .
\end{equation}
On strict intervals $V\ge0$ by concavity in $g$. Indeed $V$ is
zero at $g_i$ and nonnegative at $g_0$ where $D\ge0$.
Elsewhere we have
\[
               V=MD+M^b(tf(t)-f(t)^2/2).
\]
When $t\ge B_0$ the second term is at least $M^b t B_0/2$.
On a negative side with $j<d$,
\[
 \frac{M |D|}{M^b t}=M^{-b/2}|D|/h
     \le C M^{1-b-(1-b/2)j/d}t^{j/d-1}.
\]
This is bounded for $M,t\ge1$ by \eqref{eq:ordermatch}.
For $j\ge d$ or away from the zeros the bound is immediate.
Thus $V\ge0$ when $t\ge B_0$ if $B_0$ is large enough.

When $t\le B_0$ outside the strict intervals and $M$ is large, we
are within distance $s=O(M^{-(1-b/2)/d})$ of a saturated zero $a$,
and $V=MD+M^2H/2$. On a negative side with strict inequality
in \eqref{eq:ordermatch} we have $M|D|=o(M^b)$ uniformly there.
On a side of equality we have $j<d$ and $\alpha=b$, so \eqref{eq:gain}
applies. There $s=O(M^{-1/n})$ and Taylor expansion with
$s M^{1/n}$ bounded gives
\begin{equation}\label{eq:lowergain}
         V\ge -G M^b-O(M^{b-1/n})
           \ge -P(Y)M^b-O(M^{b-1/n})
\end{equation}
by \eqref{eq:gain} and the smoothness of $P$ near $a$.
On nonnegative sides $V\ge0$.

To integrate the first term in \eqref{eq:lowercost}, put
\[
 W(Y,M)=\int_0^\infty g(Y-s,M e^{-\mu s})\,ds,\qquad
 U=\mu M\partial_M W .
\]
The integral and its logarithmic $M$ derivative converge locally
uniformly for $M>0$. Indeed $g_i,M\partial_M g_i=O(\sqrt M)$
at small $M$ on the strict intervals, and $g_0,M\partial_M g_0$
are $O(M^{b/2})$ for all $M$ since $f(t)$ and $t f'(t)$ are bounded.
Translation along the defining characteristic gives
$(\partial_Y+\mu M\partial_M)W=g$. Together with the continuous
$M$ derivative this gives $W\in C^1$ even at corners of $h$.
As $M'=\mu(p-1)M$, along the loop $dW/dx=p g-U$ almost everywhere.
Periodicity therefore gives
\begin{equation}\label{eq:transfercost}
                    \int_0^T p g\,dx=\int_0^T U\,dx .
\end{equation}

The part of $U$ coming from $g_0$ is $O(M^{b/2})$.
All strict terms are nonnegative. Each strict zero with $d_i>1$
contributes at least $c M^{b_{d_i}}$ uniformly in $Y$ for large $M$,
by taking a full copy of its cutoff interval within the preceding
two periods in \eqref{eq:peakcost}. Near each saturated zero the
strict terms with $d_i=n$ contribute in total
\begin{equation}\label{eq:pastsum}
            P(Y)M^b+O(M^{b-1/(2n)}\log(2M)).
\end{equation}
Indeed the successive full copies have center amplitudes
$R_k=M\exp[-\mu(\ell_i(Y)+kT)]$ for $k\ge0$. Use the second
formula in \eqref{eq:peakcost} when $R_k\ge1$.
The errors sum geometrically up to the logarithm, since
$b-1/(2n)>0$. The tails with $R_k<1$ contribute $O(1)$ to both
the integral and the sum of leading terms. The leading terms
multiplied by $\mu$ yield precisely \eqref{eq:pastcost} times $M^b$.

If no side realizes equality in \eqref{eq:ordermatch}, we obtain
$U+V\ge c M^b$ uniformly for large $M$ from any strict term with
$d_i=n$. By \eqref{eq:lowercost} and \eqref{eq:transfercost} this
contradicts the upper bound along the given sequence.
Thus equality occurs, proving the first assertion.

If there is a strict zero with $n/2<d_i<n$, its contribution has
exponent $b_{d_i}> b-1/(2n)\ge b/2$. On the negative sides of
equality, combine \eqref{eq:lowergain} with \eqref{eq:pastsum}.
The leading terms cancel in the lower bound and this additional
strict term dominates all errors. Elsewhere the lower bound of
order $M^b$ still applies. Consequently $U+V\ge c' M^{b_{d_i}}$
everywhere for large $M$, again impossible. This proves the second
assertion and completes the proof of Lemma~\ref{lem:crossing}.
\qed
\section{Approaching rational steps and formal normalization}
\label{sec:formal}

We assume the more general sequence hypothesis following
Theorem~\ref{thm:action}. Formal series below are in the amplitude
with coefficients real analytic in the other variables on a neighborhood
of each real point. No common complex neighborhood of the coefficients
is assumed.

\subsection{Stationarity at the anchor}

Write \(u^*(y,t,s)\) for the critical configuration with vertex zero
fixed. The identity
\[
 \mathcal S(y+b,t,se^{\lambda b};u)
                      =\mathcal S(y,t,s;u+b\mathbf 1)
\]
implies
\[
       (\partial_y+\lambda s\partial_s)E
              =\partial_{u_0}\mathcal S(y,t,s;u^*).
\]
Indeed \(u^*_0\) is fixed and all the other partial derivatives on
the right vanish. Thus all the stationarity equations and the
zero-value equation hold through each tested order. For any fixed
order this applies eventually along each approximating sequence.

At a finite stage we may perform the substitution on the left of
\eqref{eq:normal} with an analytic \(a=O(z)\), or subtract an endpoint
difference as on the right with \(W=O(z)\). The former is an
independent change of coordinate at each site, and the latter
telescopes. Both preserve \eqref{eq:base} with \(k\) unchanged.
They preserve stationarity and the value through the tested orders
at the transformed configurations by the chain rule. These changes
compose in the same class, since for a pair of endpoints with initial
arguments \(y,z\) and \(y+t+d,z e^{\lambda d}\) the same coordinate
change acts on each argument pair. The first displacement after these
changes need no longer be zero, but is obtained by solving
\[
                    b+a(y+b,s e^{\lambda b};t)=0
\]
for the composite \(a\). Its coefficient of each fixed degree is bounded
locally uniformly in the step, independently of the period. This is
the only anchor estimate we will need.

\subsection{Inverting a scaled difference}

Fix \(t_0=2\pi p_0/q_0\in I\) reduced and put \(T=2\pi/q_0\).
Use a tested sequence with \(\nu=t-t_0>0\), \(q\nu=O(1)\). Write
\[
 \Pi f(x)=\frac1{q_0}\sum_{i=0}^{q_0-1} f(x+it_0),\qquad
 \nabla a_i=(a_{i+1}-a_i)/\nu,\quad
 \nabla^- a_i=(a_i-a_{i-1})/\nu .
\]
The index \(i\) in a phase denotes an integer. The cyclic mean
of a \(q\)-list is denoted by \([a]_q\), and \(\av f\) is the mean of \(f\)
over the phase circle. The points \(y_i=y+it\)
form a permuted uniform grid. Thus the cyclic averages of samples
of any continuous periodic function tend to its circle mean.

\begin{lemma}\label{lem:primitive}
If \(\nabla a_i=f(y_i)+o(1)\) uniformly on the cycle, with a fixed
continuous \(2\pi\)-periodic function \(f\) independent of \(\nu\) and \(q\), then uniformly
\[
          a_i-[a]_q=F(y_i)+o(1),
     \qquad F'=\Pi f,\qquad \av F=0 .
\]
The same holds for \(\nabla^-\).
\end{lemma}
\begin{proof}
The mean of \(f\) is zero by averaging. Each difference operator has a
uniformly bounded inverse on centered lists in the sup norm, since
a partial sum of increments costs at most \(q\nu\) times the norm
of the data. For a fixed Fourier mode \(e^{\ii n x}\), \(n\ne0\),
the forward inverse on the samples eventually multiplies by
\(\nu/(e^{\ii nt}-1)\). Its limit is \(1/(\ii n)\) for \(q_0\mid n\)
and zero otherwise. The backward quotient has the same limit.
Approximate \(f\) uniformly by trigonometric polynomials, subtracting
the sampled mean before each inversion. The mean-zero primitive on
the circle is also bounded in the uniform norm by a constant times
the norm of its derivative. This proves the assertion.
\end{proof}

\subsection{Two limiting actions}

Let the current edge after finitely many changes still be denoted by \(L\).
In an edge with \(x=y_i\), put \(u=u_i,\ g=\nabla u_i\), and scale
\(s=\nu^\beta r\) with \(\beta>0\). Use the divided edge
\[
             \mathcal L(x,u,g,r)=
        \nu^{-2}L(x+u,\nu g,\nu^\beta r e^{\lambda u};t).
\]
Suppose its Taylor coefficients at \(u=g=r=0\) converge as
\(\nu\to0\), uniformly for \(x\) on the real phase circle, to those of
\begin{equation}\label{eq:limittemplate}
    -\tfrac12 k(\xi,t_0)\big(g-b(\xi,u,r)\big)^2
                  +P(\xi,u,r),\qquad \xi=x+u ,
\end{equation}
where \(b\) and \(P\) vanish at \(r=0\), and are real analytic and periodic
in their first argument. In the two uses below they are polynomials
in \(r\). Write
\[
 A(\xi)=1/\Pi(1/k(\cdot,t_0))(\xi),\qquad
 \bar b=\Pi b,\qquad \bar P=\Pi P,
\]
averaging the first argument only.

\begin{lemma}\label{lem:passage}
For each \(y\) there is a formal \(T\)-periodic stationary solution
\(u(x,r)=O(r)\), \(u(y,r)=0\), with zero action, for the integrand
\begin{equation}\label{eq:effective}
        -\tfrac12 A(x+u)\big(u'-\bar b(x+u,u,r)\big)^2
                         +\bar P(x+u,u,r).
\end{equation}
Here the prime denotes differentiation in \(x\), and the action is the
integral over one period. All coefficients of the solution are
real analytic in \(x\).
\end{lemma}
\begin{proof}
Introduce the auxiliary momentum \(p_i=-\partial_g\mathcal L\)
at the transformed stationary configuration. The equations are
\[
 \nabla u_i=g_i,\qquad \nabla^- p_i=-\partial_u\mathcal L.
\]
The partial derivative is taken at fixed \(g\), including the dependence
through \(\xi=x+u\) in the limit. Solve the momentum equation
\(p_i=-\partial_g\mathcal L\) for \(g_i\) by formal inversion. The
linear coefficient \(k(y_i,t)\) is uniformly positive. Each fixed
coefficient on the resulting right sides converges uniformly to the
corresponding coefficient of
\[
           b+p/k,\qquad
           \frac{k_\xi}{2k^2}p^2-p(b_\xi+b_u)-(P_\xi+P_u),
\]
at \(k=k(\xi,t_0)\). At \(r=0\), even before passage to the limit,
the first right side starts with \(p/k(x,t)\) in the variables
\(u,p\), and the second has no constant or linear terms by
\eqref{eq:base}.

Induct on the degree in \(r\). At each fixed degree the backward
difference of the momentum coefficient uses only lower motion and
momentum coefficients. Suppose those coefficients are uniformly
within \(o(1)\) of samples of \(T\)-periodic analytic functions. Thus
the backward right side at the new order is within \(o(1)\) of a
sampled analytic profile. Lemma~\ref{lem:primitive} recovers the
centered momentum coefficient as samples of a \(T\)-periodic function
up to \(o(1)\). Its mean is fixed by setting the cyclic average of
the forward right side to zero, since the unknown mean has coefficient
\([1/k(y_i,t)]_q\) tending to a strictly positive number. This gives
convergence including the mean. Apply the forward part of the lemma
to obtain the centered position coefficient. Its constant is fixed
by the first vertex, whose degree \(h\) coefficient for \(h>0\) is
\(O(\nu^{\beta h})\) after scaling. Thus the limiting coefficient
vanishes at \(y\). The induction starts with zero constant terms and
determines the same lower coefficients for every truncation.
Only equations through each fixed order are used. The fixed
multipliers \(\nu^{-1},\nu^{-2}\) in the equations leave the vanishing
of the tested coefficients exact for each finite cycle.

Averaging the right sides holds the already obtained motions fixed,
because they have period \(T\). Since
\(\Pi(k_\xi/k^2)=A'/A^2\), the resulting differential equations are
exactly the momentum equations of \eqref{eq:effective}. In the
divided action one must substitute \(g\) before averaging. The square
term then tends coefficientwise to \(-p^2/(2k)\), whose cyclic
projection is \(-p^2/(2A)\). The mean over the grid converges to
the mean of the limiting integrand by the same sampling argument.
Every coefficient vanishes since the tested orders tend to infinity.
This proves the lemma.
\end{proof}

\subsection{Vanishing at all resonances}

If \(b=0\) and \(P=r^l e^{l\lambda u}V(\xi)\), \(l\ge1\),
then \(\Pi V=0\). Indeed write \(V_0=\Pi V\). The first possible
motion occurs at order \(l\), since the kinetic equation at each earlier
order with zero lower motions is \((A u_h')'=0\), with zero anchor.
At order \(2l\), writing \(v\) for the order-\(l\) motion, the value equation
is
\[
    -\tfrac12\int_0^T A(v')^2\,dx
                +\int_0^T v(\partial_x+l\lambda)V_0\,dx=0 .
\]
The order-\(l\) stationarity equation tested against \(v\) equates the second
integral to \(\int_0^T A(v')^2\,dx\). Hence \(v\) is constant.
Stationarity gives \((\partial_x+l\lambda)V_0=0\), so \(V_0=0\).

For the other case of \eqref{eq:limittemplate}, take
\[
 b=r^j e^{j\lambda u}D(\xi),\qquad
 P=\tfrac12 r^{2j} e^{2j\lambda u}U(\xi),\qquad
 j\ge1,\quad \av D=0 .
\]
Then
\begin{equation}\label{eq:doublezero}
                          \Pi D=\Pi U=0 .
\end{equation}
In fact the limiting formal solution involves only powers of \(r^j\),
by uniqueness of the anchored recursion. Equivalently, at each degree
outside these powers the homogeneous kinetic equation with zero anchor
forces the coefficient to vanish. Regard \(r^j\) as a new formal
variable, also for even \(j\). Put \(C=\Pi D,\ B=\Pi U,\ \mu=j\lambda\).
At first order in the new variable the equation says
\(A(u_1'-C)\) is constant, necessarily zero since \(C\) has mean zero.
At second order the zero value now gives \(\av B=0\).
Proposition~\ref{prop:real} applies to \eqref{eq:effective}, proving
\eqref{eq:doublezero}.

Here is the elementary analytic division used to pass from rational
steps to the whole interval.
\begin{lemma}\label{lem:division}
If \(f(y,t)\) is periodic and jointly real analytic and at each rational
step its cyclic mean is identically zero, then
\(\Delta_t v=v(y+t,t)-v(y,t)=f(y,t)\) has a jointly real analytic
periodic solution of zero phase mean.
\end{lemma}
\begin{proof}
The mean of \(f\) is zero by continuity. For \(n\ne0\) divide its \(n\)th
Fourier coefficient by \(e^{\ii nt}-1\). The zeros of the denominator
are real and simple. The hypothesis kills the numerator at every
such step in \(I\), giving removable singularities. On a small complex
neighborhood of a compact subinterval the Fourier coefficients decay
uniformly exponentially. Outside disks of radius \(1/|n|\) about the
zeros, the inverse denominator is uniformly bounded by rescaling and
periodicity. For large \(|n|\) the disks meeting a smaller neighborhood
lie in the first neighborhood with centers in \(I\). The maximum principle
on each disk gives the same exponential bound there. Handle the
finitely many remaining coefficients by removability. Normal convergence
on a smaller phase strip proves the lemma.
\end{proof}

\subsection{The induction}

At the start of stage \(j\ge1\) assume
\[
             L(y,0,z;t)=O(z^{2j-1}),\qquad
             L_d(y,0,z;t)=O(z^j).
\]
These conditions hold at \(j=1\) by \eqref{eq:base}.

\emph{The odd order.}
Set \(l=2j-1\) and \(V=[z^l]L(y,0,z;t)\), where brackets with a
monomial denote coefficient extraction. Use \(s=\nu^{2/l}r\).
The divided edge has the pure-potential limit above with profile
\(V(\cdot,t_0)\), since the linear terms in \(d\) gain at least
\(\nu^{2j/l-1}\), and the unperturbed quadratic term survives.
Every other omitted monomial has positive power of \(\nu\).
Thus \(\Pi V(\cdot,t_0)=0\) at every rational \(t_0\).
Use Lemma~\ref{lem:division} to solve \(\Delta_t W_l=V\)
and subtract the endpoint difference in \eqref{eq:normal} for
\(W=z^l W_l\). This kills the degree-\(l\) value without changing
the derivative below degree \(j\).

\emph{The even order.}
Define \(kD=[z^j] L_d(y,0,z;t)\) in the new edge. This uses
the full derivative after the preceding subtraction. In particular
the term subtracted from the derivative there is
\(z^l(\partial_y+l\lambda)W_l(y+t,t)\), which affects this
coefficient when \(l=j=1\). Subtract the
endpoint difference for \(W=c(t)z^j\), changing \(kD\) to
\(kD-j\lambda c\) without changing the diagonal. Choose
\[
                 c(t)=\frac{\av D}{j\lambda\av{1/k}}
\]
and write \(D\) for the corrected function of zero mean. Now set
\(s=\nu^{1/j}r\). In the divided edge only the quadratic term at
\(z=0\), the coefficient of \(z^j d\) and the diagonal coefficient of
\(z^{2j}\) survive. Completing the square gives the second case of
\eqref{eq:limittemplate} with \(D\) as above and
\[
                   U=kD^2+2[z^{2j}]L(y,0,z;t)
\]
evaluated at \(t=t_0\). Thus \eqref{eq:doublezero} holds at every
rational step.

Solve \(\Delta_t a_j=D\) and perform the change on the left of
\eqref{eq:normal} with \(a=z^j a_j\).
The new second argument at \(d=0\) is \(z^jD\).
The unperturbed quadratic term contributes \(-kD\) to the
coefficient of \(z^j d\), canceling the previous \(kD\).
Indeed the derivative of the new second argument at zero is
\(1+z^j(\partial_y+j\lambda)a_j(y+t,t)\), and the correction
to one multiplies a term already of order at least \(j\) in \(z\).
The new diagonal term of order \(2j\) is \(U/2\), and there are
no lower terms. Indeed the changes of phase and amplitude affect
these leading terms only at higher orders. Solve
\(\Delta_t W_{2j}=U/2\) and subtract the corresponding endpoint
difference of degree \(2j\). This leaves the hypotheses at stage
\(j+1\).

The orders of the successive changes tend to infinity. Their formal
composition gives \eqref{eq:normal} as a formal series in \(z\) with
analytic coefficients. All uses of the limit lemma are at fixed
finite stages. We next pass to convergence.
\section{Joint analytic convergence}\label{sec:converge}

The formal construction gives real analytic coefficients on the
whole step interval. Their complex neighborhoods could a priori
shrink with the order. We first recover a common domain by working
with the momentum as a second unknown. We then estimate the size of
the coefficients by moving the step off the real axis.

\subsection{Projected equations}

Use the edge at reference phase $y$ with independent displacement
$u$ and excess increment $d$, writing
\[
  \mathcal L(y,t,u,d,s)=L(y+u,d,s e^{\lambda u};t).
\]
The formal change of vertex coordinate gives a formal solution
$u=u(y,t,s)=O(s)$ of the stationarity equation, with $d=\Lap u$
and $\Lap u=u(y+t)-u(y)$. Indeed the consecutive differences
cancel from the two adjacent edges, and the remaining terms have
zero first derivatives at zero new displacements. The change has
invertible formal derivative there. These are identities for every
step, including irrational steps.

We impose $\av{u}=0$, with brackets denoting full phase mean.
For this, replace the formal solution by
\[
           c(t,s)+u(y+c(t,s),t,s e^{\lambda c(t,s)}).
\]
The mean condition determines $c=O(s)$ successively with coefficient
one. Stationarity is preserved, since adding a common displacement
$c$ to both endpoints translates $y$ by $c$ and replaces $s$ by
$s e^{\lambda c}$. This substitution also preserves the property
that the value of the edge along the solution is a formal
consecutive difference. We work with this normalized solution
from now on.

Put $p=-\mathcal L_d$ and
$\nabla_t p=p(y)-p(y-t)$. Stationarity reads
$\nabla_t p=-\mathcal L_u$. By \eqref{eq:base} we can solve
analytically for $d$ in terms of $u,p,s$. This gives
\begin{equation}\label{eq:convsys}
 \Lap u=p/k+F(y,t,u,p,s),\qquad
 \nabla_t p=G(y,t,u,p,s).
\end{equation}
Here $k=k(y,t)$. Both $F,G$ and their derivatives in $(u,p)$
vanish at $u=p=s=0$. In particular the right sides have no
translated unknowns.

Project $G$ to its mean-free part by $Qv=v-\av v$.
For given right sides $f,g$ in place of $F,G$, solve the resulting
linear equations by
\begin{equation}\label{eq:convinverse}
 p^0=\nabla_t^{-1}Qg,\qquad
 p=p^0-\frac{\av{p^0/k+f}}{\av{1/k}},\qquad
 u=\Lap^{-1}(p/k+f).
\end{equation}
Both inverses are taken with zero mean. On a Fourier mode of
index $l\ne0$ they divide by $1-e^{-\ii l t}$ and
$e^{\ii l t}-1$, respectively. At every irrational real step
these formulas are forced mode by mode at each order in $s$,
where $f,g$ at that order use only lower coefficients of $u,p$.
No estimate for the inverses at an irrational step is needed.

\subsection{A common complex domain}

Fix a compact subinterval of $I$ and a small open complex rectangle
$\mathcal D$ about it whose closure has real part in $I$.
Choose it small enough that $1/k$ is analytic on a neighborhood
of the closed rectangle times a fixed phase strip, that
$\av{1/k}$ stays away from zero, and that $F,G$ are analytic
on a common product neighborhood there. On a slightly narrower
phase strip use the Banach algebra $\mathcal B_\rho$ with norm
\[
            \|v\|_\rho=\sum_{l\in\ZZ}|\widehat v_l|e^{\rho|l|}.
\]
Cauchy estimates on the larger strip and a fixed polydisk in $u,p,s$
give summable Fourier bounds and geometric bounds for the Taylor
coefficients. Thus $F,G$ act analytically on a uniform small ball
of $\mathcal B_\rho^2$ for $|s|$ small, with bounded holomorphic
dependence on $t$.

Every coefficient of $u,p$ extends holomorphically to $\mathcal D$
with values in this same algebra. Induct in \eqref{eq:convinverse}.
At each division all real poles of the individual Fourier
components are removable. Indeed the numerator at real $t$ agrees
with that of the given formal solution, and therefore vanishes
at every zero of the denominator, which is simple. The quotient
matches the given coefficient at all irrational real steps, hence
at every real step by continuity. The second division uses the
just reconstructed $p$ and its prescribed mean.

To justify the norm assertion, for any holomorphic
$v:\mathcal D\to\mathcal B_\rho$ and compact $E\subset\mathcal D$
we have
\[
               \sum_l e^{\rho|l|}\sup_E|\widehat v_l|<\infty .
\]
In fact use the disk mean bound for $|\widehat v_l|$ with a fixed
small radius, bound each disk integral by the integral on a
slightly larger compact in $\mathcal D$, and sum. For large $|l|$
the inverse multiplier is uniformly bounded outside the disks of
radius $1/|l|$ about its poles, by rescaling and periodicity.
On disks meeting $E$ apply the maximum principle to the quotient
after removing the poles. Their closures lie in the larger
compact for $|l|$ sufficiently large. The finitely many remaining
quotients are holomorphic after removal. This proves local normal
convergence of the divided series in $\mathcal B_\rho$ without
any change in $\mathcal D$ between orders.

\subsection{An exponential bound on the coefficients}

For nonreal $t\in\mathcal D$ put
$\delta=\min(1,|\operatorname{Im}t|)$. The inverse multipliers
on all nonconstant modes have modulus at most
$(1-e^{-|\operatorname{Im}t|})^{-1}$. The operator
\eqref{eq:convinverse} thus has norm at most $C\delta^{-2}$.
Apply this operator to $F,G$ by iteration. For $w=(u,p)$ the
pair of nonlinearities has norm bounded by $C'(|s|+\|w\|^2)$
and Lipschitz constant at most $C'(|s|+r)$ on the ball of
radius $r$, for small $r,|s|$. It follows that the iteration
is a contraction of the ball of radius $a_0\delta^2$ into itself
when $|s|\le c_0\delta^4$. Choose the positive constant $a_0$
sufficiently small first and then $c_0$, independently of $t$.
This iteration uses only the divided equations. It never evaluates
a function at the translated phase $y+t$, which for nonreal $t$ could
leave the strip.
Its fixed point is analytic in $s$ by locally uniform convergence,
and its coefficients are precisely those of the recursion.
Cauchy estimates give
\[
             \|w_j(t)\|\le C_1(C_2\delta^{-4})^j,\qquad
             w_j=[s^j]w .
\]

Fix a compact subset of $\mathcal D$ and disks of a common small
radius centered at its points and contained in $\mathcal D$.
For any norm-one continuous linear functional $\ell$ on
$\mathcal B_\rho^2$ apply the disk mean inequality to
$\log|\ell(w_j(t))|$, using holomorphy through the real axis
proved above. The displayed bound holds almost everywhere on each
disk, and the disk averages of $\log(1/\delta)$ are bounded
uniformly by integrability of $|\log r|$ at $r=0$.
Taking the supremum over $\ell$ now gives
$\|w_j(t)\|\le C_3 C_4^j$ throughout the compact subset.
This proves joint analytic convergence. Both equations in
\eqref{eq:convsys}, including the discarded mean equation,
hold on real steps by their formal identities.

\subsection{The analytic consecutive difference}

Set $a(y,z;t)=u(y,t,z)$ and denote the left side of
\eqref{eq:normal} by $\widetilde L(y,d,z;t)$. Its diagonal
$\widetilde L(y,0,z;t)$ is a formal consecutive difference by
construction and the mean normalization. Its full mean and
each resonant Fourier coefficient at the corresponding real
steps therefore vanish identically in $z$ by convergence.
The same division argument as above gives a periodic analytic
primitive $W$ of zero phase mean with
\[
                \Lap W(y,z;t)=\widetilde L(y,0,z;t).
\]
Indeed the compact bounds for the divided Fourier series hold
uniformly on smaller closed $z$ disks, giving joint holomorphy.
Here $W=0$ for $z=0$.

Subtract $W(y+t+d,z e^{\lambda d};t)-W(y,z;t)$ from
$\widetilde L$. The result vanishes for $d=0$. Its $d$ derivative
there is independent of $y$. To see this, the new action is
stationary at zero displacements by the invertible vertex
substitution and cancellation of the consecutive differences.
The derivative coming from the common displacement in a single
edge vanishes identically by the diagonal identity. Thus the
$d$ derivative agrees at consecutive phases, so is constant in
phase for irrational steps and hence for all steps by continuity.
The subtracted derivative is
$(\partial_y+\lambda z\partial_z)W(y+t,z;t)$.
Call the remaining derivative $c_1(t,z)$. Since $c_1(t,0)=0$, we may add
to $W$ the analytic function
\[
                      \int_0^z \frac{c_1(t,r)}{\lambda r}\,dr .
\]
This leaves the diagonal identity unchanged and kills the remaining
$d$ derivative. Analytic division by $d^2$ now gives
\eqref{eq:normal}, with $K(y,0,0;t)=k(y,t)>0$.
This proves Theorem~\ref{thm:action}.
\qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}